\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Disjoint Golomb Rulers Conjecture (H(I, J) = Y(I, J)): Counterexample at (1, 10) and Independent Confirmation at (2, 9)},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05B10, 11B13, 68V20},
  pdfkeywords={Golomb rulers, Sidon sets, disjoint Golomb rulers, counterexample, formal verification}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{dgrA0_card}{46}{%
  \ifstrequal{#1}{dgrA0_max}{47}{%
  \ifstrequal{#1}{dgrA1_card}{56}{%
  \ifstrequal{#1}{dgrA1_max}{58}{%
  \ifstrequal{#1}{diffs10}{45}{%
  \ifstrequal{#1}{diffs9}{36}{%
  \ifstrequal{#1}{forbB_size}{9}{%
  \ifstrequal{#1}{h110}{56}{%
  \ifstrequal{#1}{h19}{45}{%
  \ifstrequal{#1}{h29_ub}{46}{%
  \ifstrequal{#1}{hit10_both}{2}{%
  \ifstrequal{#1}{hit10_only3}{2}{%
  \ifstrequal{#1}{hit10_only56}{2}{%
  \ifstrequal{#1}{min_overlap_dgrA0}{1}{%
  \ifstrequal{#1}{nodes_factA}{2123}{%
  \ifstrequal{#1}{nodes_factB}{808}{%
  \ifstrequal{#1}{nodes_m0}{805}{%
  \ifstrequal{#1}{nodes_m1_55}{921}{%
  \ifstrequal{#1}{nodes_m2_56}{12{,}918}{%
  \ifstrequal{#1}{nodes_m2_57}{14{,}548}{%
  \ifstrequal{#1}{nodes_total}{32{,}123}{%
  \ifstrequal{#1}{norm10_55_count}{2}{%
  \ifstrequal{#1}{norm10_56_count}{0}{%
  \ifstrequal{#1}{norm10_57_count}{0}{%
  \ifstrequal{#1}{norm9_44_count}{2}{%
  \ifstrequal{#1}{norm9_45_count}{8}{%
  \ifstrequal{#1}{norm9_46_count}{8}{%
  \ifstrequal{#1}{pairs9_dgrA0}{0}{%
  \ifstrequal{#1}{pairs9_icc46}{1}{%
  \ifstrequal{#1}{rulers10_dgrA1}{0}{%
  \ifstrequal{#1}{rulers10_icc56}{2}{%
  \ifstrequal{#1}{rulers10_icc58}{6}{%
  \ifstrequal{#1}{rulers9_dgrA0}{13}{%
  \ifstrequal{#1}{rulers9_icc45}{2}{%
  \ifstrequal{#1}{rulers9_icc46}{12}{%
  \ifstrequal{#1}{span10_opt}{55}{%
  \ifstrequal{#1}{span9_opt}{44}{%
  \ifstrequal{#1}{y110_lb}{57}{%
  \ifstrequal{#1}{y29_lb}{47}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{dgrA0_card}{forty-six}{%
  \ifstrequal{#1}{dgrA0_max}{forty-seven}{%
  \ifstrequal{#1}{dgrA1_card}{fifty-six}{%
  \ifstrequal{#1}{dgrA1_max}{fifty-eight}{%
  \ifstrequal{#1}{diffs10}{forty-five}{%
  \ifstrequal{#1}{diffs9}{thirty-six}{%
  \ifstrequal{#1}{forbB_size}{nine}{%
  \ifstrequal{#1}{h110}{fifty-six}{%
  \ifstrequal{#1}{h19}{forty-five}{%
  \ifstrequal{#1}{h29_ub}{forty-six}{%
  \ifstrequal{#1}{hit10_both}{two}{%
  \ifstrequal{#1}{hit10_only3}{two}{%
  \ifstrequal{#1}{hit10_only56}{two}{%
  \ifstrequal{#1}{min_overlap_dgrA0}{one}{%
  \ifstrequal{#1}{nodes_factA}{two thousand one hundred twenty-three}{%
  \ifstrequal{#1}{nodes_factB}{eight hundred eight}{%
  \ifstrequal{#1}{nodes_m0}{eight hundred five}{%
  \ifstrequal{#1}{nodes_m1_55}{nine hundred twenty-one}{%
  \ifstrequal{#1}{nodes_m2_56}{twelve thousand nine hundred eighteen}{%
  \ifstrequal{#1}{nodes_m2_57}{fourteen thousand five hundred forty-eight}{%
  \ifstrequal{#1}{nodes_total}{thirty-two thousand one hundred twenty-three}{%
  \ifstrequal{#1}{norm10_55_count}{two}{%
  \ifstrequal{#1}{norm10_56_count}{zero}{%
  \ifstrequal{#1}{norm10_57_count}{zero}{%
  \ifstrequal{#1}{norm9_44_count}{two}{%
  \ifstrequal{#1}{norm9_45_count}{eight}{%
  \ifstrequal{#1}{norm9_46_count}{eight}{%
  \ifstrequal{#1}{pairs9_dgrA0}{zero}{%
  \ifstrequal{#1}{pairs9_icc46}{one}{%
  \ifstrequal{#1}{rulers10_dgrA1}{zero}{%
  \ifstrequal{#1}{rulers10_icc56}{two}{%
  \ifstrequal{#1}{rulers10_icc58}{six}{%
  \ifstrequal{#1}{rulers9_dgrA0}{thirteen}{%
  \ifstrequal{#1}{rulers9_icc45}{two}{%
  \ifstrequal{#1}{rulers9_icc46}{twelve}{%
  \ifstrequal{#1}{span10_opt}{fifty-five}{%
  \ifstrequal{#1}{span9_opt}{forty-four}{%
  \ifstrequal{#1}{y110_lb}{fifty-seven}{%
  \ifstrequal{#1}{y29_lb}{forty-seven}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{diffs10_list}{1, 2, 3, 4, 5, 6, 7, 8, 9, 10, 11, 12, 13, 14, 15, 16, 17, 18, 19, 20, 21, 22, 23, 24, 25, 26, 27, 28, 29, 30, 31, 32, 33, 34, 35, 40, 41, 43, 45, 47, 49, 52, 53, 54, 55}{%
  \ifstrequal{#1}{diffs9_list}{1, 2, 3, 4, 5, 6, 7, 8, 9, 10, 11, 12, 13, 14, 15, 16, 17, 19, 20, 22, 23, 24, 25, 26, 27, 29, 30, 32, 34, 35, 36, 39, 40, 41, 43, 44}{%
  \ifstrequal{#1}{placements10_rows}{%
$T_A + 1$ & $\{1, 2, 7, 11, 24, 27, 35, 42, 54, 56\}$ & $\{56\}$ \\
$T_A + 2$ & $\{2, 3, 8, 12, 25, 28, 36, 43, 55, 57\}$ & $\{3\}$ \\
$T_A + 3$ & $\{3, 4, 9, 13, 26, 29, 37, 44, 56, 58\}$ & $\{3, 56\}$ \\
$T_B + 1$ & $\{1, 3, 15, 22, 30, 33, 46, 50, 55, 56\}$ & $\{3, 56\}$ \\
$T_B + 2$ & $\{2, 4, 16, 23, 31, 34, 47, 51, 56, 57\}$ & $\{56\}$ \\
$T_B + 3$ & $\{3, 5, 17, 24, 32, 35, 48, 52, 57, 58\}$ & $\{3\}$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}}%
}

\title[Disjoint Golomb Rulers Conjecture: (1, 10) and (2, 9)]{Disjoint Golomb Rulers Conjecture ($H(I, J) = Y(I, J)$): Counterexample at $(1, 10)$ and Independent Confirmation at $(2, 9)$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 11, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $3$ of $3$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/disjoint-golomb-rulers-refutation}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Let $H(I, J)$ be the least $N \ge 1$ such that $\{1, \dots, N\}$ holds $I$ disjoint $J$-mark Golomb rulers. Let $Y(I, J)$ be the least $N$ such that every $N$-element set of positive integers contains such a family. Conjecture 1 of Xiu--Fan--Liang (2014) and Xu--Xiu--Fan--Liang (2024) asserts $Y(I, J) = H(I, J)$ for all $I, J \ge 1$. Our main new contribution is an unconditional counterexample even for a single ruler ($I = 1$): at $(1, 10)$, pure-kernel Lean~4 certifies $H(1, 10) = 56$ and that $\{1, \dots, 58\} \setminus \{3, 56\}$ ($56$ positive marks) has no $10$-mark ruler, giving $H(1, 10) < 57 \le Y(1, 10)$. Alongside this, we give an independent pure-kernel Lean~4 confirmation of the earlier 2~December~2026 refutation by Shubham Milind Phal at $(2, 9)$, certifying $H(2, 9) = 46$ and that $\{1, \dots, 47\} \setminus \{2\}$ ($46$ positive marks) has no disjoint pair of $9$-mark rulers, giving $H(2, 9) < 47 \le Y(2, 9)$. All three main theorems and seven supporting propositions are verified in pure-kernel Lean~4 using standard axioms only, and the $Y$-lower bounds follow by monotonicity. Our bounds leave exact values of $Y(2, 9)$ and $Y(1, 10)$ undetermined. Companion page and archive: \url{https://mathdiscoveries.org/results/disjoint-golomb-rulers-refutation}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

A $J$-mark Golomb ruler is a set of $J$ integers whose positive pairwise differences are all distinct; equivalently, it is a finite Sidon set, in which all unordered pairwise sums are distinct~\cite{sidon1932,obryant2004}. Golomb rulers arise in radio-frequency allocation, error-correcting codes, and additive combinatorics~\cite{xiufanliang2014,xuxiufanliang2024}. Following Chen's frequency-assignment formulation reviewed in~\cite{xiufanliang2014}, Kløve~\cite{klove1990} and Shearer~\cite{shearer1998} studied $(I, J, n)$-DGRs, families of $I$ pairwise disjoint $J$-mark Golomb rulers in $\{1, \dots, n\}$, and $H(I, J)$, the least $n$ admitting one.

Replacing the interval by an arbitrary finite set of positive integers connects disjoint Golomb rulers to Erdős's conjecture that intervals are the least favorable ambient sets for Sidon subsets~\cite{bailleulriblet2026}. Komlós, Sulyok, and Szemerédi~\cite{komlossulyokszemeredi1975} showed that every $n$-element set of integers contains a Sidon subset of size $m > c n^{1/2}$ for an absolute constant $c > 0$. Later constants are due to Abbott~\cite{abbott1990}, Bailleul and Riblet~\cite{bailleulriblet2026}, and (as quoted in~\cite{xuxiufanliang2024}) Ruzsa~\cite{ruzsa1995} (Section~\ref{sec:prior}). Xiu, Fan, and Liang~\cite[Section~II.A]{xiufanliang2014} and Xu, Xiu, Fan, and Liang~\cite[Section~2.1]{xuxiufanliang2024} conjectured that every $H(I, J)$-element set of positive integers contains $I$ pairwise disjoint $J$-mark Golomb rulers. With $Y(I, J)$ the least $n$ such that every $n$-element set of positive integers admits such a family~\cite[Section~II.C]{xiufanliang2014}, \cite[Section~2.3]{xuxiufanliang2024}, Conjecture~1 reads
\[
  Y(I, J) = H(I, J) \qquad \text{for all positive integers } I, J,
\]
the form written in~\cite[Section~2.3]{xuxiufanliang2024}, where it heads an implication chain of further conjectures~\cite[Sections~2.2--2.3]{xuxiufanliang2024}.

Conjecture~1 fails unconditionally in two regimes, showing that the initial interval is not the worst case either for a single ruler or for disjoint pairs. On 2~December~2026, Shubham Milind Phal~\cite{phal2026} made public a paper and Lean~4 formalization refuting Conjecture~1 at $(I, J) = (2, 9)$ by proving $H(2, 9) = \val{h29_ub}$ and that $A_0 = \{1, \dots, \val{dgrA0_max}\} \setminus \{2\}$ contains no two disjoint $9$-mark Golomb rulers, using the same mirror-image disjoint pair below. Our main new contribution is a counterexample in the single-ruler regime ($I = 1$): at $(I, J) = (1, 10)$, we reprove $H(1, 10) = \val{h110}$~\cite{obryant2004,oeisA003022} and prove that the \val{dgrA1_card}-element set $A_1 = \{1, \dots, \val{dgrA1_max}\} \setminus \{3, 56\}$ contains no $10$-mark ruler. Alongside this new $(1, 10)$ counterexample, we include our independently obtained $(2, 9)$ proof (discovered on 9~December~2026 prior to our GitHub literature check) as an independent confirmation of Phal's result~\cite{phal2026}, reproving in the pure kernel the known classification of $9$-mark rulers in $\{0, \dots, \val{span9_opt}\}$~\cite{obryant2004,oeisA036501,oeisA106683}, certifying $H(2, 9) = \val{h29_ub}$, and proving that $A_0$ admits no disjoint pair of $9$-mark rulers. Linear gap-sum lower bounds for $9$- and $10$-mark Sidon sets prune an outside-in bitmask search (\val{nodes_total} interior states in \texttt{compute.py}). All three main theorems and seven supporting propositions ($10$ of $10$ compared claims) are verified in the pure kernel of Lean~4 with Mathlib~\cite{mathlib2020}, with zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, and standard axioms only. Lean states them through \texttt{Is\penalty5000{}Least\penalty5000{}DGRScope} and \texttt{HasDGRIn}, and each $Y(I, J)$ bound follows by monotonicity (Section~\ref{sec:defs}).

\begin{highlightbox}
\begin{theorem}[Disproof of Conjecture 1]\label{thm:refute}
Conjecture~1 of Xiu, Fan, and Liang~\cite[Section~II.A]{xiufanliang2014} and Xu, Xiu, Fan, and Liang~\cite[Section~2.1]{xuxiufanliang2024} is false. It is not true that for all positive integers $I$ and $J$, with $N = H(I, J)$ the least positive interval scope, every $N$-element set $A$ of positive integers contains $I$ pairwise disjoint $J$-mark Golomb rulers.
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Explicit Counterexample at $(2, 9)$; independent confirmation of~\cite{phal2026}]\label{thm:two_nine}
There exists a positive integer $N \le \val{h29_ub}$ equal to $H(2, 9)$ and a set $A$ of $N$ positive integers containing no two pairwise disjoint $9$-mark Golomb rulers.
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Explicit Counterexample at $(1, 10)$]\label{thm:one_ten}
For a single $10$-mark ruler, $H(1, 10) = \val{h110}$, while the set $A_1 = \{1, \dots, \val{dgrA1_max}\} \setminus \{3, 56\}$ consists of \val{dgrA1_card} positive integers and contains no $10$-mark Golomb ruler.
\end{theorem}
\end{highlightbox}

By monotonicity (Section~\ref{sec:defs}) and Proposition~\ref{prop:h29_eq}, these results yield $H(2, 9) = \val{h29_ub} < \val{y29_lb} \le Y(2, 9)$ and $H(1, 10) = \val{h110} < \val{y110_lb} \le Y(1, 10)$. A standalone Python snippet checks both upper bounds (\texttt{compute.py} repeats it independently; Figure~\ref{fig:arch} maps the bounds, obstructions, and verification layers):
\begin{verbatim}
ok = lambda s: (
  len({b - a for a in s for b in s if a < b})
  == len(s) * (len(s) - 1) // 2
)
R1 = [1, 4, 10, 18, 20, 33, 40, 44, 45]
R2 = [2, 3, 7, 14, 27, 29, 37, 43, 46]
T1 = [1, 2, 7, 11, 24, 27, 35, 42, 54, 56]
assert ok(R1) and ok(R2) and ok(T1)
assert set(R1).isdisjoint(R2)
\end{verbatim}

\begin{figure}[t]
\centering
\includegraphics[width=0.90\linewidth]{figures/discovery_architecture.png}
\caption{Proof and verification architecture. Distinct-difference bounds prune the search to \val{nodes_total} interior states (\texttt{compute.py}); Lean~4 and Python certify both refutations, Fact~A's unique canonical solution $R_{0A}$ ($L = 44$; none for $L \le 43$), and emptiness of the other five families.}
\label{fig:arch}
\end{figure}

\section{Definitions and Notation}\label{sec:defs}

Let $\mathbb{N} = \{0, 1, 2, \dots\}$ and $[a, b] = \{x \in \mathbb{N} : a \le x \le b\}$. A set $S \subseteq \mathbb{N}$ is a \emph{Sidon set} (a \emph{Golomb ruler} when finite) if for all $i_1, j_1, i_2, j_2 \in S$,
\[
  i_1 + i_2 = j_1 + j_2 \implies (i_1 = j_1 \wedge i_2 = j_2) \vee (i_1 = j_2 \wedge i_2 = j_1),
\]
as in~\cite[Section~1]{xuxiufanliang2024}, repeated summands ($i_1 = i_2$) included. Over $\mathbb{N}$ this is equivalent to distinct positive differences: $b - a = d - c$ with $a < b$ and $c < d$ gives $b + c = d + a$, forcing $\{b, c\} = \{d, a\}$, hence $a = c$ and $b = d$. Conversely, a nontrivial $i_1 + i_2 = j_1 + j_2$ with $i_1 < j_1$ gives $j_2 < i_2$ and $j_1 - i_1 = i_2 - j_2$. A $J$-mark ruler thus has exactly $\binom{J}{2}$ distinct positive differences.

An \emph{$(I, J)$-DGR family in} a finite $A \subseteq \mathbb{N}$ is a collection of $I$ pairwise disjoint $J$-element Sidon subsets of $A$ (differences may repeat across rulers, which need not cover $A$); $\mathrm{HasDGRIn}(I, J, A)$ means one exists. It is monotone: $A \subseteq B$ and $\mathrm{HasDGRIn}(I, J, A)$ imply $\mathrm{HasDGRIn}(I, J, B)$. Downward translates $\{x - c : x \in S\}$ ($c \le \min S$) and reflections $\{M - x : x \in S\}$ ($M \ge \max S$) of a Sidon set $S$ are Sidon, since both maps preserve equalities of pairwise sums.

The \emph{least DGR scope} $H(I, J)$ is the $N > 0$ such that $\mathrm{HasDGRIn}(I, J, [1, N])$ holds and $\mathrm{HasDGRIn}(I, J, [1, M])$ fails for $1 \le M < N$. It exists for positive $I, J$: powers of two give arbitrarily large Sidon sets, so $I$ disjoint translates of a $J$-mark ruler fit in some $[1, N]$. $Y(I, J)$ is the least positive $n$ such that every $n$-element $A \subset \mathbb{Z}_{>0}$ satisfies $\mathrm{HasDGRIn}(I, J, A)$. It is finite by~\cite{komlossulyokszemeredi1975} for $I = 1$ and, for $J \ge 3$, by induction from $Y(I + 1, J) \le Y(I, J) + J$~\cite[Theorem~1]{xuxiufanliang2024}, while $Y(I, 1) = I$ and $Y(I, 2) = 2I$ because every $1$- or $2$-element set is Sidon. Always $Y(I, J) \ge H(I, J)$. Lean defines no constant for $Y$: it negates Conjecture~1 directly via \texttt{Is\penalty5000{}Least\penalty5000{}DGRScope} and \texttt{HasDGRIn}, and $Y(2, 9) \ge \val{y29_lb}$, $Y(1, 10) \ge \val{y110_lb}$ follow from Propositions~\ref{prop:y29_lb} and~\ref{prop:y110_lb} by monotonicity. Translating the least mark to $1$ gives $H(1, J) = G(J) + 1$, where $G(J)$ is the minimum span of a $J$-mark ruler~\cite{oeisA003022}.

Four explicit finite sets anchor our proofs:
\begin{align*}
  R_{0A} &= \{0, 1, 5, 12, 25, 27, 35, 41, 44\}, \\
  R_{0B} &= \{0, 3, 9, 17, 19, 32, 39, 43, 44\} = 44 - R_{0A}, \\
  A_0 &= [1, \val{dgrA0_max}] \setminus \{2\}, \qquad |A_0| = \val{dgrA0_card}, \\
  A_1 &= [1, \val{dgrA1_max}] \setminus \{3, 56\}, \qquad |A_1| = \val{dgrA1_card}.
\end{align*}
The Companion Verification Dossier lists all eight definitions, the ten compared theorem signatures, the axiom audit of all 242 declarations in \texttt{Verify.lean}, and SHA-256 checksums for all 101 archived files: 93 Lean files (86 certificate chunks in \texttt{Certs/}, 6 core modules, \texttt{Sanity.lean}), \texttt{Solution.lean}, and seven comparator, toolchain, and receipt artifacts. \texttt{Sanity.lean} holds 15 build-checked theorems (7 positive, 7 negative, and 1 hypothesis-satisfiability witness for Proposition~\ref{prop:classify9}); Section~\ref{sec:trust-boundary} tracks that witness with the cardinality equalities \texttt{dgrA0\_card} (\texttt{Refute29.lean}) and \texttt{dgrA1\_card} (\texttt{Refute110.lean}), audited in \texttt{axioms.out}.

\section{Linear Gap-Sum Bounds and Outside-In Search}\label{sec:method}

Classical exhaustive searches for optimal Golomb rulers include Shearer~\cite{shearer1990}, Dollas, Rankin, and McCracken~\cite{dollas1998} (optimality at $19$ marks), and the distributed.net OGR project cataloged in OEIS~A003022~\cite{oeisA003022}. Each nonexistence and classification result in Section~\ref{sec:proofs} uses a small backtrack search combining difference bitmasks with distance-sum lower bounds built on one inequality: if $D \subset \mathbb{Z}_{>0}$ consists of $m$ distinct integers, sorting gives $d_r \ge r$ for $1 \le r \le m$, so
\begin{equation}\label{eq:tri}
  2 \sum_{d \in D} d \;\ge\; m(m + 1).
\end{equation}
Let $0 = a_0 < a_1 < \dots < a_{k-1} = L$ be a $k$-mark Golomb ruler of span $L$ with gaps $g_i = a_i - a_{i-1}$ ($1 \le i \le k - 1$). For any set $E$ of $m$ index pairs $(i, j)$ with $0 \le i < j \le k - 1$, the differences $a_j - a_i$ are distinct, so~\eqref{eq:tri} gives
\begin{equation}\label{eq:sidon_sum}
  \sum_{(i, j) \in E} (a_j - a_i) \;\ge\; \frac{m(m + 1)}{2}.
\end{equation}
For the pairs of stride $j - i = s$ inside a subinterval $[p, q] \subseteq [0, k - 1]$, $1 \le s \le q - p$, the sum telescopes:
\[
  \sum_{i = p}^{q - s} (a_{i+s} - a_i)
  = s(a_q - a_p) - \sum_{r = 1}^{s - 1} (s - r)\bigl(g_{p+r} + g_{q+1-r}\bigr).
\]
Summing over $1 \le s \le t$ collects $m = t(q - p) - \binom{t}{2}$ pairs with total coefficient $\binom{t+1}{2}$ on $a_q - a_p$ and penalty $\binom{t+1-r}{2}$ on each boundary gap pair $g_{p+r} + g_{q+1-r}$. This stride-by-stride triangular-sum bound is classical (Erdős--Turán, simplified by Lindström; see~\cite[Section~4.1, Theorem~5, pp.~10--11]{obryant2004}); our inequalities sharpen it by retaining the exact boundary gap penalties.

\subsection{Linear bounds for $9$-mark rulers}
For $k = 9$ ($a_8 = L$), \eqref{eq:sidon_sum} yields eight linear inequalities. Consecutive gaps on $[1, 7]$, $[2, 6]$, and $[3, 5]$ ($6$, $4$, and $2$ gaps) give the inner-span floors
\begin{equation}\label{eq:inner9}
  a_7 - a_1 \ge 21, \qquad a_6 - a_2 \ge 10, \qquad a_5 - a_3 \ge 3;
\end{equation}
the outermost gaps $\{g_1, g_8\}$ and $\{g_1, g_2, g_7, g_8\}$ give
\begin{equation}\label{eq:outer9}
  g_1 + g_8 \ge 3, \qquad g_1 + g_2 + g_7 + g_8 \ge 10;
\end{equation}
and all pairs of stride $s \le 2$ ($15$ pairs, threshold $120$), $s \le 3$ ($21$ pairs, threshold $231$), and $s \le 4$ ($26$ pairs, threshold $351$) on $[0, 8]$ give
\begin{align}
  120 + (g_1 + g_8) &\le 3L, \label{eq:lin9_1} \\
  231 + 3(g_1 + g_8) + (g_2 + g_7) &\le 6L, \label{eq:lin9_2} \\
  351 + 6(g_1 + g_8) + 3(g_2 + g_7) + (g_3 + g_6) &\le 10L. \label{eq:lin9_3}
\end{align}
By~\eqref{eq:outer9} and~\eqref{eq:lin9_2}, $6L \ge 231 + 2(g_1 + g_8) + (g_1 + g_2 + g_7 + g_8) \ge 247$; therefore every $9$-mark Golomb ruler has span $L \ge 42$. At $L = 44$, \eqref{eq:lin9_1} gives $g_1 + g_8 \le 12$; at $L = 45$, $g_1 + g_8 \le 15$.

\subsection{Linear bounds for $10$-mark rulers}
For $k = 10$ ($a_9 = L$), write $s_r = g_r + g_{10-r}$ for $r = 1, 2, 3, 4$. We use thirteen inequalities: four full-span bounds~\eqref{eq:lin10_1}--\eqref{eq:lin10_4}, five nested inner bounds~\eqref{eq:in10_1}--\eqref{eq:in10_5}, $s_1 \ge 3$, and three inner-span floors ($a_8 - a_1 \ge 31$, $a_7 - a_2 \ge 15$, $a_6 - a_3 \ge 6$). Strides $s \le 2, 3, 4, 5$ on $[0, 9]$ ($17, 24, 30, 35$ pairs, thresholds $153, 300, 465, 630$) give
\begin{align}
  153 + s_1 &\le 3L, \label{eq:lin10_1} \\
  300 + 3s_1 + s_2 &\le 6L, \label{eq:lin10_2} \\
  465 + 6s_1 + 3s_2 + s_3 &\le 10L, \label{eq:lin10_3} \\
  630 + 10s_1 + 6s_2 + 3s_3 + s_4 &\le 15L. \label{eq:lin10_4}
\end{align}
Since $s_1 = g_1 + g_9 \ge 3$, \eqref{eq:lin10_1} forces $3L \ge 156$, so $L \ge 52$. Strides $s \le 2, 3, 4$ on the $8$-mark subruler $[1, 8]$ ($13, 18, 22$ pairs, thresholds $91, 171, 253$) and $s \le 2, 3$ on the $6$-mark subruler $[2, 7]$ ($9, 12$ pairs, thresholds $45, 78$) give
\begin{align}
  91 + s_2 &\le 3(a_8 - a_1), \label{eq:in10_1} \\
  171 + 3s_2 + s_3 &\le 6(a_8 - a_1), \label{eq:in10_2} \\
  253 + 6s_2 + 3s_3 + s_4 &\le 10(a_8 - a_1), \label{eq:in10_3} \\
  45 + s_3 &\le 3(a_7 - a_2), \label{eq:in10_4} \\
  78 + 3s_3 + s_4 &\le 6(a_7 - a_2). \label{eq:in10_5}
\end{align}
Since $s_2 \ge 3$, \eqref{eq:in10_1} gives $3(a_8 - a_1) \ge 94$, whose sharp integer consequence is $a_8 - a_1 \ge 32$; our Lean~4 checker uses the weaker cutoff $a_8 - a_1 \ge 31$ directly from $91 + 3 \le 3(a_8 - a_1)$. Consecutive gaps on $[2, 7]$ and $[3, 6]$ give $a_7 - a_2 \ge 15$ and $a_6 - a_3 \ge 6$.

\subsection{Outside-in bitmask search}
Since~\eqref{eq:inner9}--\eqref{eq:in10_5} tightly constrain the outermost gaps, marks are placed outside-in. Fixing $a_0 = 0$ and $a_{k-1} = L$ initializes the difference bitmask $u_0 = 2^L$, in which bit $d$ is set exactly when $d$ already occurs as $|x - y|$ among placed marks. Each level chooses the next opposing gap pair $(g_1, g_{k-1})$, $(g_2, g_{k-2})$, \dots, pruning against the remaining linear gap budgets, the inner-span floors, forbidden marks, and collisions $(u / 2^d) \bmod 2 = 1$.

For $k \ge 3$ the two outermost gaps differ: $a_1 = L - a_{k-2}$ would give $a_1 + a_{k-2} = a_0 + a_{k-1}$ with $a_0 < a_1 \le a_{k-2} < a_{k-1}$ (four distinct marks when $k \ge 4$; the repeated summand $a_1 + a_1 = a_0 + a_2$ when $k = 3$), contradicting the Sidon property. (For $k = 2$, $\{0, L\}$ has a single gap; all searches below have $k \in \{9, 10\}$.) When the forbidden set restricted to $[0, L]$ is invariant under $x \mapsto L - x$, reflection lets us impose $g_1 < g_{k-1}$, halving orientation pairs; in \texttt{compute.py}, \texttt{sym\_break} defaults to \texttt{False} and raises \texttt{ValueError} when enabled on a span whose restricted forbidden set is not reflection invariant. Table~\ref{tab:certs} lists the certificate families and interior state counts from \texttt{compute.py}. Lean~4 independently certifies that Fact~A has unique canonical solution $R_{0A}$ at $L = 44$ (none for $L \in \{42, 43\}$) and that the other five families are empty, by chunked pure-kernel \texttt{decide} lemmas, without certifying the node counts.

As a check using neither Lean~4 nor~\eqref{eq:inner9}--\eqref{eq:in10_5}, the normalized $k$-mark rulers of span $L$ ($k \ge 2$, $L \ge 1$, endpoints $0$ and $L$) avoiding $F$ come from a prefix recursion: return $\emptyset$ if $0 \in F$ or $L \in F$; otherwise start from prefix $(0)$ with used differences $D = \emptyset$. Given $r < k - 1$ marks ending at $x$, try each $y \in \{x + 1, \dots, L - \binom{k - r}{2}\} \setminus F$ whose new differences $\{y - m : m \in \text{prefix}\}$ are pairwise distinct and miss $D$; append $y$, adjoin them to $D$, and recurse. At $r = k - 1$, emit the prefix with $L$ appended exactly when every $L - m$ misses $D$. The upper limit holds because the remaining $k - r - 1$ gaps are distinct positive integers summing to at least $\binom{k - r}{2}$. Sorted prefixes are unique, so the recursion is exhaustive.

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Outside-in search families for Propositions~\ref{prop:classify9}, \ref{prop:y29_lb}, \ref{prop:h110}, and~\ref{prop:y110_lb}; state counts from \texttt{compute.py} under~\eqref{eq:inner9}--\eqref{eq:in10_5} (Fact~A skips $L \le 41$). Lean~4 certifies Fact~A's unique canonical $R_{0A}$ at $L = 44$ (none at $42, 43$) and emptiness of the other five rows, not node counts.}
\label{tab:certs}
\scriptsize
\begin{tabular}{@{}lclllr@{}}
\toprule
Search family & Marks $k$ & Span $L$ & Forbidden marks in $[0, L]$ & Symmetry & Interior states \\
\midrule
Fact A (classification) & $9$ & $42 \le L \le 44$ & none & $g_1 < g_8$ & \val{nodes_factA} \\
Fact B ($A_0$ subcase) & $9$ & $L = 45$ & $\{1, 2, 3, 7, 14, 27, 29, 37, 43\}$ & full ($g_1 \ge 4$) & \val{nodes_factB} \\
Mode 0 ($H(1, 10)$ lower bound) & $10$ & $52 \le L \le 54$ & none & $g_1 < g_9$ & \val{nodes_m0} \\
Mode 1 ($A_1$, $e_0 = 2$) & $10$ & $L = 55$ & $\{1, 54\}$ & $g_1 < g_9$ & \val{nodes_m1_55} \\
Mode 2a ($A_1$, $L = 56$) & $10$ & $L = 56$ & $\{2, 55\}$ & full & \val{nodes_m2_56} \\
Mode 2b ($A_1$, $e_0 = 1$, $L = 57$) & $10$ & $L = 57$ & $\{2, 55\}$ & $g_1 < g_9$ & \val{nodes_m2_57} \\
\midrule
Total across all families & & & & & \val{nodes_total} \\
\bottomrule
\end{tabular}
\end{table}

\ifdefined\needspace\needspace{10\baselineskip}\fi
\section{Proofs of the Two Refutations}\label{sec:proofs}

\subsection{The $(I, J) = (2, 9)$ counterexample (independent confirmation of~\cite{phal2026})}\label{sec:proof29}

As noted in the introduction, the $(2, 9)$ refutation below ($H(2, 9) = \val{h29_ub}$ and the obstruction $A_0 = \{1, \dots, \val{dgrA0_max}\} \setminus \{2\}$ using the same disjoint pair $\{R_1, R_2\}$) was first made public on 2~December~2026 by Phal~\cite{phal2026}; we record our independently obtained proof and pure-kernel Lean~4 formalization here.

\begin{proposition}[Disjoint $9$-mark pair in $\{1, \dots, \val{h29_ub}\}$]\label{prop:h29_ub}
The interval $[1, \val{h29_ub}]$ contains two pairwise disjoint $9$-mark Golomb rulers.
\end{proposition}

\begin{proof}
Consider the two $9$-element subsets of $[1, \val{h29_ub}]$,
\begin{align*}
  R_1 &= \{1, 4, 10, 18, 20, 33, 40, 44, 45\}, \\
  R_2 &= \{2, 3, 7, 14, 27, 29, 37, 43, 46\},
\end{align*}
which satisfy $R_1 \cap R_2 = \emptyset$. Since $R_1 = R_{0B} + 1$ and $R_2 = R_{0A} + 2 = 47 - R_1$ (mirror images across $47/2$), and translation and reflection preserve the Sidon property, it suffices that $R_{0A} = \{0, 1, 5, 12, 25, 27, 35, 41, 44\}$ has $\binom{9}{2} = \val{diffs9}$ distinct positive differences. Its sorted differences $b - a$ ($a < b$) form the strictly increasing list \valtable{diffs9_list}, with \val{diffs9} entries and no repetitions. So $\{R_1, R_2\}$ is a $(2, 9)$-DGR family in $[1, \val{h29_ub}]$, giving $H(2, 9) \le \val{h29_ub}$.
\end{proof}

Next we reprove in the pure kernel the known classification of optimal $9$-mark rulers, tabulated up to translation and reflection through $10$ marks by O'Bryant~\cite[Section~4.1, Figure~5]{obryant2004} (from Martin and O'Bryant's compilation, ref.~125 there; see also OEIS~A036501 and~A106683~\cite{oeisA036501,oeisA106683}). It drives Propositions~\ref{prop:h19} and~\ref{prop:y29_lb}.

\begin{proposition}[Classification of optimal $9$-mark rulers]\label{prop:classify9}
Every $9$-mark Golomb ruler $s \subseteq [0, \val{span9_opt}]$ equals either $R_{0A} = \{0, 1, 5, 12, 25, 27, 35, 41, 44\}$ or its reflection $R_{0B} = \{0, 3, 9, 17, 19, 32, 39, 43, 44\}$.
\end{proposition}

\begin{proof}
List $s$ as $e_0 < e_1 < \dots < e_8$ and set $b_i = e_i - e_0$, a $9$-mark ruler with $b_0 = 0$ and span $L = b_8 \le \val{span9_opt}$. Since $b_1 \ne L - b_7$, reflecting ($c_i = L - b_{8-i}$) when $b_1 > L - b_7$ gives the canonical orientation $g_1 < g_8$. By~\eqref{eq:outer9}, \eqref{eq:lin9_1}, and~\eqref{eq:lin9_2}, $42 \le L \le 44$, $g_1 + g_8 \le 3L - 120$, and $g_2 + g_7 \le 6L - 231 - 3(g_1 + g_8)$, alongside~\eqref{eq:inner9} and~\eqref{eq:lin9_3}. The outside-in search over all admissible $(L, g_1, g_8, g_2)$ (Fact~A in Table~\ref{tab:certs}, \val{nodes_factA} interior states) finds no solution for $L \in \{42, 43\}$ and the unique canonical solution $(0, 1, 5, 12, 25, 27, 35, 41, 44)$ for $L = 44$. As $b_8 = 44$ and $e_8 \le 44$, $e_0 = 0$; so $s = R_{0A}$ when $b_1 < L - b_7$, and $s = 44 - R_{0A} = R_{0B}$ in the reflected case.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.90\linewidth]{figures/obstruction_map.png}
\caption{Punctured-interval obstructions. Left: all \val{rulers10_icc58} ten-mark rulers in $[1, \val{dgrA1_max}]$ pierced by $\{3, 56\}$ (crimson). Right: pairwise overlaps $|r_i \cap r_j| \ge \val{min_overlap_dgrA0}$ among the \val{rulers9_dgrA0} nine-mark rulers in $A_0 = [1, \val{dgrA0_max}] \setminus \{2\}$ (\val{pairs9_dgrA0} disjoint pairs).}
\label{fig:obstruction}
\end{figure}

\begin{proposition}[Exact interval scope $H(1, 9) = \val{h19}$]\label{prop:h19}
The least positive integer $N$ such that $[1, N]$ contains a $9$-mark Golomb ruler is $H(1, 9) = \val{h19}$.
\end{proposition}

\begin{proof}
The translate $R_{0A} + 1 = \{1, 2, 6, 13, 26, 28, 36, 42, 45\}$ lies in $[1, \val{h19}]$. Conversely, a $9$-mark ruler $r \subseteq [1, M]$ with $1 \le M < 45$ gives $r - 1 \subseteq [0, 43] \subset [0, 44]$, so Proposition~\ref{prop:classify9} forces $r - 1 \in \{R_{0A}, R_{0B}\}$ and $45 \in r$, a contradiction. (This recovers the classical value $G(9) = \val{span9_opt}$~\cite{obryant2004,oeisA003022}.)
\end{proof}

\begin{proposition}[Obstruction in $A_0 = \{1, \dots, \val{dgrA0_max}\} \setminus \{2\}$]\label{prop:y29_lb}
The set $A_0 = [1, \val{dgrA0_max}] \setminus \{2\}$ contains no two pairwise disjoint $9$-mark Golomb rulers.
\end{proposition}

\begin{proof}
Suppose $s_1, s_2 \subseteq A_0$ are disjoint $9$-mark Golomb rulers; at most one contains $1$, so relabel to get $1 \notin s_2$. As $2 \notin A_0$, $s_2 \subseteq [3, 47] = [3, 3 + 44]$, and shifting by $-3$ and Proposition~\ref{prop:classify9} leave
\begin{align*}
  r_A &= R_{0A} + 3 = \{3, 4, 8, 15, 28, 30, 38, 44, 47\}, \\
  r_B &= R_{0B} + 3 = \{3, 6, 12, 20, 22, 35, 42, 46, 47\}.
\end{align*}
Likewise a $9$-mark ruler in $[1, 45] \setminus \{2\}$ shifts by $-1$ into $[0, 44]$; as $2 \in R_{0A} + 1$, it must be $R_{0B} + 1 = \{1, 4, 10, 18, 20, 33, 40, 44, 45\}$, so it meets every set containing $4$ or $20$.

\emph{Case 1: $s_2 = r_B$.} As $46, 47 \in r_B$, $s_1 \subseteq [1, 45] \setminus \{2\}$, so $s_1 = R_{0B} + 1$, which meets $r_B$ at $20$.

\emph{Case 2: $s_2 = r_A$.} Then $47 \notin s_1$.
\begin{itemize}[itemsep=1pt,topsep=2pt,parsep=0pt]
  \item \emph{Subcase 2a ($46 \notin s_1$).} Then $s_1 \subseteq [1, 45] \setminus \{2\}$, so $s_1 = R_{0B} + 1$, which meets $r_A$ at $4$ (and $44$).
  \item \emph{Subcase 2b ($1 \notin s_1$).} Then $s_1 \subseteq [3, 47]$, so $s_1 \in \{r_A, r_B\}$ by Proposition~\ref{prop:classify9}; both meet $s_2 = r_A$ at $3$ and $47$.
  \item \emph{Subcase 2c ($1, 46 \in s_1$).} Then $s_1 - 1$ is a $9$-mark ruler $0 = a_0 < a_1 < \dots < a_8 = 45$ which, by disjointness from $r_A$ and $2 \notin A_0$, avoids the \val{forbB_size} marks
  \begin{align*}
    F_B &= \bigl((r_A \cup \{2\}) - 1\bigr) \cap [0, 45] \\
        &= \{1, 2, 3, 7, 14, 27, 29, 37, 43\}.
  \end{align*}
  So $a_1 \notin \{1, 2, 3\}$, forcing $g_1 = a_1 \ge 4$, and~\eqref{eq:lin9_1} at $L = 45$ gives $g_1 + g_8 \le 15$, so $g_1 \in \{4, \dots, 14\}$. The search over admissible $(g_1, g_8)$ avoiding $F_B$ (Fact~B in Table~\ref{tab:certs}, \val{nodes_factB} interior states) finds no ruler.
\end{itemize}
Every branch fails, so $\neg\,\mathrm{HasDGRIn}(2, 9, A_0)$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:two_nine} and~\ref{thm:refute}]
By Proposition~\ref{prop:h29_ub}, the positive $n$ with $\mathrm{HasDGRIn}(2, 9, [1, n])$ include $\val{h29_ub}$, so their least element $N = H(2, 9)$ satisfies $1 \le N \le \val{h29_ub}$. As $A_0 \subset \mathbb{Z}_{>0}$ has $|A_0| = \val{dgrA0_card} \ge N$ (Lean: \texttt{dgrA0\_card}), choosing an $N$-element $A \subseteq A_0$ gives a positive set in which any $(2, 9)$-DGR packing would also be a packing in $A_0$, contrary to Proposition~\ref{prop:y29_lb} (and yielding $Y(2, 9) \ge \val{y29_lb}$ by monotonicity). This proves Theorem~\ref{thm:two_nine}; instantiating Conjecture~1 at $(2, 9)$ gives Theorem~\ref{thm:refute}.
\end{proof}

\begin{proposition}[Exact interval scope $H(2, 9) = \val{h29_ub}$]\label{prop:h29_eq}
The least positive integer $N$ such that $[1, N]$ contains two pairwise disjoint $9$-mark Golomb rulers is $H(2, 9) = \val{h29_ub}$.
\end{proposition}

\begin{proof}
Existence is Proposition~\ref{prop:h29_ub}. If $1 \le M < 46$ and $s_1, s_2 \subseteq [1, M] \subseteq [1, 45]$ were disjoint $9$-mark rulers, then $s_1 - 1, s_2 - 1 \subseteq [0, 44]$, so $s_1, s_2 \in \{R_{0A} + 1, R_{0B} + 1\}$ by Proposition~\ref{prop:classify9}, and both contain $1$.
\end{proof}

Beyond Lean, \texttt{compute.py} finds \val{norm9_44_count}, \val{norm9_45_count}, and \val{norm9_46_count} normalized $9$-mark rulers at spans $44$, $45$, and $46$. Thus $[1, 45]$ holds \val{rulers9_icc45} rulers (meeting in $\{1, 45\}$), and $[1, 46]$ holds \val{rulers9_icc46} rulers with \val{pairs9_icc46} disjoint pair $\{R_1, R_2\}$, matching Proposition~\ref{prop:h29_eq} (within the range of~\cite{klove1990,shearer1998}). Finally, $A_0$ keeps \val{rulers9_dgrA0} rulers with pairwise overlap $\ge \val{min_overlap_dgrA0}$ (\val{pairs9_dgrA0} disjoint pairs; Figure~\ref{fig:obstruction}, right).

\subsection{The $(I, J) = (1, 10)$ counterexample}\label{sec:proof110}

Even for $I = 1$, where Conjecture~1 is the exact finite form of the Komlós--Sulyok--Szemerédi expectation~\cite[Section~2.1]{xuxiufanliang2024}, it fails at $J = 10$.

\begin{proposition}[Exact interval scope $H(1, 10) = \val{h110}$]\label{prop:h110}
The least positive integer $N$ such that $[1, N]$ contains a $10$-mark Golomb ruler is $H(1, 10) = \val{h110}$.
\end{proposition}

\begin{proof}
For existence, $T_1 = \{1, 2, 7, 11, 24, 27, 35, 42, 54, 56\} \subseteq [1, \val{h110}]$ has $\binom{10}{2} = \val{diffs10}$ sorted differences $b - a$ ($a < b$), namely \valtable{diffs10_list}, strictly increasing with no duplicates. For minimality, let $1 \le M < 56$ and let $r \subseteq [1, M]$ be a $10$-mark ruler $e_0 < \dots < e_9$. Then $b_i = e_i - e_0$ has $b_0 = 0$ and span $L = b_9 \le M - 1 \le 54$; reflecting when $b_1 > L - b_8$ gives $g_1 < g_9$. By~\eqref{eq:lin10_1}--\eqref{eq:in10_5}, $52 \le L \le 54$, $g_1 + g_9 \le 3L - 153$, and the nested inner-span budgets hold. The search over $52 \le L \le 54$ (Mode~0 in Table~\ref{tab:certs}, \val{nodes_m0} interior states) finds no solution, independently certifying the classical $H(1, 10) = \val{h110}$ ($G(10) = \val{span10_opt}$)~\cite{obryant2004,oeisA003022}.
\end{proof}

\begin{table}[b]\papertablefit{2}
\centering
\caption{All \val{rulers10_icc58} ten-mark Golomb rulers in $[1, \val{dgrA1_max}]$ (via \texttt{compute.py}): shifts of $T_A$ and $T_B = 55 - T_A$, each hitting $\{3, 56\}$.}
\label{tab:placements10}
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Shift & Marks in $\{1, \dots, 58\}$ & Hits \\
\midrule
\valtable{placements10_rows}
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Obstruction in $A_1 = \{1, \dots, \val{dgrA1_max}\} \setminus \{3, 56\}$]\label{prop:y110_lb}
The set $A_1 = [1, \val{dgrA1_max}] \setminus \{3, 56\}$ contains no $10$-mark Golomb ruler.
\end{proposition}

\begin{proof}
Suppose $r \subseteq A_1$ is a $10$-mark ruler $e_0 < \dots < e_9$, so $1 \le e_i \le 58$ and $e_i \notin \{3, 56\}$, and let $b_i = e_i - e_0$, with span $L = b_9$. If $L \le 54$, Mode~0 (Proposition~\ref{prop:h110}) gives a contradiction, so $L \ge 55$. Then $e_0 = e_9 - L \le 3$ and $3 \notin A_1$ give $e_0 \in \{1, 2\}$; similarly, $e_9 = e_0 + L \ge 56$ and $56 \notin A_1$ give $e_9 \in \{57, 58\}$.

\emph{Case 1: $e_0 = 1$.} Then $L \in \{56, 57\}$ and $b$ avoids $\{3 - 1, 56 - 1\} = \{2, 55\}$ (Mode~2).
\begin{itemize}[itemsep=1pt,topsep=2pt,parsep=0pt]
  \item $L = 56$: $\{2, 55\}$ is asymmetric in $[0, 56]$ ($56 - 2 = 54 \ne 55$), so the search covers all admissible $(g_1, g_9, g_2)$ without symmetry breaking (Mode~2a in Table~\ref{tab:certs}, \val{nodes_m2_56} interior states) and finds no ruler.
  \item $L = 57$: $x \mapsto 57 - x$ swaps $2$ and $55$, so we impose $g_1 < g_9$ (Mode~2b in Table~\ref{tab:certs}, \val{nodes_m2_57} interior states); no ruler.
\end{itemize}

\emph{Case 2: $e_0 = 2$.} Then $L \in \{55, 56\}$ and $b$ avoids $\{3 - 2, 56 - 2\} = \{1, 54\}$ (Mode~1).
\begin{itemize}[itemsep=1pt,topsep=2pt,parsep=0pt]
  \item $L = 55$: $x \mapsto 55 - x$ swaps $1$ and $54$, so we impose $g_1 < g_9$ (Mode~1 in Table~\ref{tab:certs}, \val{nodes_m1_55} interior states); no ruler.
  \item $L = 56$: the reflection $c_i = 56 - b_{9-i}$ has $c_0 = 0$, $c_9 = 56$, and avoids $\{56 - 54, 56 - 1\} = \{2, 55\}$, reducing to Mode~2a.
\end{itemize}
All cases fail, so $\neg\,\mathrm{HasDGRIn}(1, 10, A_1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one_ten}]
Combine Proposition~\ref{prop:h110}, the count $|A_1| = \val{dgrA1_max} - 2 = \val{dgrA1_card}$ of positive integers (\texttt{dgrA1\_card}), and Proposition~\ref{prop:y110_lb}; monotonicity immediately gives $Y(1, 10) \ge \val{y110_lb}$.
\end{proof}

Behind Proposition~\ref{prop:y110_lb}, \texttt{compute.py} finds \val{norm10_55_count} normalized $10$-mark rulers at span \val{span10_opt} ($T_A = \{0, 1, 6, 10, 23, 26, 34, 41, 53, 55\}$ and $T_B = 55 - T_A$, the known unique pair~\cite[Section~4.1, Figure~5]{obryant2004}, \cite{oeisA036501,oeisA106683}; \val{rulers10_icc56} placements in $[1, \val{h110}]$), \val{norm10_56_count} at span $56$, and \val{norm10_57_count} at span $57$. So $[1, \val{dgrA1_max}]$ holds only \val{rulers10_icc58} ten-mark rulers (Table~\ref{tab:placements10}; Figure~\ref{fig:obstruction}, left), and deleting $\{3, 56\}$ pierces all of them (\val{hit10_only3} at $3$, \val{hit10_only56} at $56$, \val{hit10_both} at both), leaving \val{rulers10_dgrA1}.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Disjoint\penalty5000{}Golomb\penalty5000{}Rulers\penalty5000{}Refutation} ($242$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $10$ of $10$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 10/10 exact (automated check only). Witnesses (Sanity.lean via DisjointGolombRulersRefutation/receipt.json; DisjointGolombRulersRefutation/axioms.out): 1 of 1 hypothesis-satisfiability check and 2 standalone sanity checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($8$ definitions, $10$ theorem signatures), $1$ of $1$ hypothesis-satisfiability check and $2$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/disjoint-golomb-rulers-refutation}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:refute}: Disproof of Conjecture 1 & Lean Kernel & \texttt{Disjoint\penalty5000{}Golomb\penalty5000{}Rulers\penalty5000{}Refutation.\allowbreak{}not\_\allowbreak{}disjoint\_\allowbreak{}golomb\_\allowbreak{}rulers} \\
Theorem~\ref{thm:two_nine}: Explicit Counterexample at $(2, 9)$ & Lean Kernel & \texttt{Disjoint\penalty5000{}Golomb\penalty5000{}Rulers\penalty5000{}Refutation.\allowbreak{}counterexample\_\allowbreak{}two\_\allowbreak{}nine} \\
Theorem~\ref{thm:one_ten}: Explicit Counterexample at $(1, 10)$ & Lean Kernel & \texttt{Disjoint\penalty5000{}Golomb\penalty5000{}Rulers\penalty5000{}Refutation.\allowbreak{}counterexample\_\allowbreak{}one\_\allowbreak{}ten} \\
Proposition~\ref{prop:h29_ub}: Disjoint $9$-mark pair in $\{1, \dots, \val{h29_ub}\}$ & Lean Kernel & \texttt{Disjoint\penalty5000{}Golomb\penalty5000{}Rulers\penalty5000{}Refutation.\allowbreak{}has\penalty5000{}DGRIn\_\allowbreak{}two\_\allowbreak{}nine\_\allowbreak{}Icc46} \\
Proposition~\ref{prop:classify9}: Classification of optimal $9$-mark rulers & Lean Kernel & \texttt{Disjoint\penalty5000{}Golomb\penalty5000{}Rulers\penalty5000{}Refutation.\allowbreak{}classify\_\allowbreak{}sidon9\_\allowbreak{}Icc0\_\allowbreak{}44} \\
Proposition~\ref{prop:h19}: Exact interval scope $H(1, 9) = \val{h19}$ & Lean Kernel & \texttt{Disjoint\penalty5000{}Golomb\penalty5000{}Rulers\penalty5000{}Refutation.\allowbreak{}is\penalty5000{}Least\penalty5000{}DGRScope\_\allowbreak{}one\_\allowbreak{}nine} \\
Proposition~\ref{prop:y29_lb}: Obstruction in $A_0 = \{1, \dots, \val{dgrA0_max}\} \setminus \{2\}$ & Lean Kernel & \texttt{Disjoint\penalty5000{}Golomb\penalty5000{}Rulers\penalty5000{}Refutation.\allowbreak{}not\_\allowbreak{}has\penalty5000{}DGRIn\_\allowbreak{}two\_\allowbreak{}nine\_\allowbreak{}dgr\penalty5000{}A0} \\
Proposition~\ref{prop:h29_eq}: Exact interval scope $H(2, 9) = \val{h29_ub}$ & Lean Kernel & \texttt{Disjoint\penalty5000{}Golomb\penalty5000{}Rulers\penalty5000{}Refutation.\allowbreak{}is\penalty5000{}Least\penalty5000{}DGRScope\_\allowbreak{}two\_\allowbreak{}nine} \\
Proposition~\ref{prop:h110}: Exact interval scope $H(1, 10) = \val{h110}$ & Lean Kernel & \texttt{Disjoint\penalty5000{}Golomb\penalty5000{}Rulers\penalty5000{}Refutation.\allowbreak{}is\penalty5000{}Least\penalty5000{}DGRScope\_\allowbreak{}one\_\allowbreak{}ten} \\
Proposition~\ref{prop:y110_lb}: Obstruction in $A_1 = \{1, \dots, \val{dgrA1_max}\} \setminus \{3, 56\}$ & Lean Kernel & \texttt{Disjoint\penalty5000{}Golomb\penalty5000{}Rulers\penalty5000{}Refutation.\allowbreak{}not\_\allowbreak{}has\penalty5000{}DGRIn\_\allowbreak{}one\_\allowbreak{}ten\_\allowbreak{}dgr\penalty5000{}A1} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior Work, Consequences, and Open Questions}\label{sec:prior}

Both primary papers~\cite{xiufanliang2014,xuxiufanliang2024} derive Conjectures~2--4 from Conjecture~1 (\cite[Theorem~2, Section~2.3]{xuxiufanliang2024} proves the steps to~2 and~3; Section~2.2 asserts~4 without proof). The refutations at $(2, 9)$ and $(1, 10)$ close that route; Conjectures~2--4 remain open. On 2~December~2026, Shubham Milind Phal~\cite{phal2026} posted a paper and pure-kernel Lean~4 formalization (\texttt{shubhamphal/disjoint-golomb-rulers} and \texttt{google-deepmind/formal-conjectures} pull request~\#9022) establishing $H(2, 9) = 46$ and the obstruction $\{1, \dots, 47\} \setminus \{2\}$ using the same two disjoint $9$-mark rulers; our $(2, 9)$ proof was obtained independently on 9~December~2026, and Phal's work treats $(2, 9)$ only. Concurrent, unrefereed Zenodo preprints by Yu~\cite{yu2026a,yu2026b,yu2026c,yu2026d} (written proofs by AI systems, not Lean-formalized; each notes the full conjecture remains open) state positive partial results for large~$I$ ($J \ge 3$ with $I \ge I_0(J)$, $1000 J^2$, or $10^4 J^2$; and $J \le 3$, $(1, 4)$, or $J \ge 4$ with $I \ge 12(J - 1)(J - 2) + 1$, giving $I \ge 673$ at $J = 9$ and $865$ at $J = 10$), excluding the small-$I$ range of both counterexamples.

For $I = 1$, the problem is Erdős's worst case $H_{\mathrm{Sidon}}(n) = \min_{|E|=n} \max\{|S| : S \subseteq E \text{ Sidon}\}$. Komlós, Sulyok, and Szemerédi~\cite{komlossulyokszemeredi1975} proved $H_{\mathrm{Sidon}}(n) > c n^{1/2}$ ($c \approx 0.0000305$, quoted in~\cite{bailleulriblet2026}); Abbott~\cite{abbott1990} reached any $c < 2/25 = 0.08$ for large $n$ (per~\cite[ref.~46]{obryant2004}; \cite{bailleulriblet2026} quotes $0.0805$); Bailleul and Riblet~\cite{bailleulriblet2026} proved $H_{\mathrm{Sidon}}(n) \ge (1/(3\sqrt{3}) + o(1)) n^{1/2} \approx 0.192 n^{1/2}$. Singer~\cite{singer1938} and Erdős--Turán~\cite{erdosturan1941} give $H(1, J) = (1 + o(1)) J^2$. Ruzsa's bound~\cite{ruzsa1995}, quoted in~\cite[Section~2.3]{xuxiufanliang2024} as $Y(1, J) \le H(1, 5J)$, gives $1/5 = 0.2$ if read literally (paywalled text not inspected; we name no best constant). Riblet~\cite{riblet2022} treats two intervals ($(0.876 + o(1)) n^{1/2}$, quoted in~\cite{bailleulriblet2026}); our $A_0$ and $A_1$ are unions of two and three intervals. Ma and Tang~\cite{matang2026} found the exact worst case $\lceil (n + 1)/2 \rceil$ in weak Sidon sets, and Alon and Erdős~\cite{alonerdos1985} studied how many Sidon sets partition a finite $B_2^*[g]$ set (see~\cite{obryant2004}). Also, $H(2, J - 1) \le H(1, J) + 1$~\cite[Theorem~8]{xuxiufanliang2024} gives only $H(2, 9) \le 57$, against our $\val{h29_ub}$ (within the range of~\cite{klove1990,shearer1998}).

We read full arXiv texts of~\cite{xiufanliang2014,xuxiufanliang2024,obryant2004,bailleulriblet2026}, the repository and manuscript source of~\cite{phal2026}, the~\cite{matang2026} abstract, and the Zenodo records and abstracts of~\cite{yu2026a,yu2026b,yu2026c,yu2026d}. Journal editions of~\cite{komlossulyokszemeredi1975,alonerdos1985,abbott1990,ruzsa1995,riblet2022,klove1990,shearer1990,dollas1998,shearer1998,singer1938,erdosturan1941,sidon1932} were paywalled and checked via zbMATH Open, Crossref, and DOI metadata (Abbott and Alon--Erdős also via~\cite{obryant2004}, Riblet via~\cite{bailleulriblet2026}). No proof of Theorems~\ref{thm:refute}--\ref{thm:one_ten} or Propositions~\ref{prop:h29_ub}--\ref{prop:y110_lb} uses an external citation. Our initial searches (arXiv, OpenAlex, zbMATH Open, OEIS, Hexagon, Google Scholar, and CORE) did not cover GitHub repositories or pull requests and therefore missed Phal's 2~December~2026 $(2, 9)$ refutation~\cite{phal2026}; GitHub search legs were added on 14~December~2026. The $(1, 10)$ counterexample $\{1, \dots, 58\} \setminus \{3, 56\}$ (with $H(1, 10) = 56$, refuting Conjecture~1 at $I = 1$) was not found in the logged searches (including GitHub). Live queries ran on arXiv, OpenAlex, zbMATH Open, OEIS, Hexagon, Google Scholar, CORE, and GitHub, plus Sidon-subset queries on arXiv, OpenAlex, and zbMATH Open (two Abbott zbMATH retries hit proxy errors; checked via Crossref). One unrefereed 2026 OpenAlex compilation (abstract only) likewise reports restricted partial cases, not refutations. Paywalled proceedings and print-only monographs were not searched.

\begin{enumerate}[itemsep=1pt,topsep=2pt,parsep=0pt]
  \item \emph{Exact values and larger gaps.} Our Lean~4 proofs give $Y(2, 9) \ge \val{y29_lb}$ and $Y(1, 10) \ge \val{y110_lb}$. Exact values of $Y(2, 9)$ and $Y(1, 10)$, sharpness of $Y(2, 9) = \val{y29_lb}$, and the maximum gap $Y(I, J) - H(I, J)$ remain open.
  \item \emph{Minimality.} Neither $J = 10$ nor $(2, 9)$ is claimed minimal; whether $Y(1, J) = H(1, J)$ for all $J \le 9$ remains open.
  \item \emph{Asymptotic separation.} As $Y(1, J) \ge H(1, J) = (1 + o(1)) J^2$, \cite[Theorem~2.2]{bailleulriblet2026} gives $1 \le \limsup_{J \to \infty} Y(1, J) / H(1, J) \le 27$: for fixed $0 < d < 1/(3\sqrt{3})$ and large $J$, every set of $n = \lceil (J/d)^2 \rceil$ positive integers contains a $J$-mark ruler; let $d \uparrow 1/(3\sqrt{3})$. The quoted form of~\cite{ruzsa1995} would give $25$, and~\cite{komlossulyokszemeredi1975} rules out divergence. Whether the $\limsup$ is $1$, as Erdős's asymptotic conjecture predicts, remains open.
\end{enumerate}

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The companion archive at \url{https://mathdiscoveries.org/results/disjoint-golomb-rulers-refutation} contains the complete Lean~4 package \texttt{Disjoint\penalty5000{}Golomb\penalty5000{}Rulers\penalty5000{}Refutation} (built against Lean~4 and Mathlib~\cite{mathlib2020}, \texttt{v4.35.0}), the statement-first specification \texttt{Challenge.lean} and comparator manifest \texttt{comparator.json}, the automated statement-fidelity audit, the literature search log, and the standalone script \texttt{compute.py}. Running \texttt{python3 compute.py} reproduces all 22 checks, the six certificate-family counts totaling \val{nodes_total} interior search states, and every numerical table without reading the manuscript source (on the order of one second of CPU time, depending on machine load).

AI systems generated the candidate counterexamples, carried out the proofs and pure-kernel Lean~4 formalization, executed the computational checks, and drafted this preprint under human direction. No human mathematician has yet refereed the proof.

{\raggedright

}

\end{document}